\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \newline\url{#3}.}

\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\comp}[1]{\overline{#1}}
\newcommand{\opt}{d'}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf1}

\newcommand{\mc}{\operatorname{mc}}
\newcommand{\msc}{\mu_*}
\newcommand{\off}{\lambda_*}

\hypersetup{
  pdftitle={Approximating directed density on disjoint vertex sets},
  pdfauthor={Formal Network Science},
  pdfsubject={Charikar's question on the complexity of disjoint directed density},
  pdfkeywords={Directed densest subgraph, maximum cut, hardness of approximation, semidefinite programming, expander graphs}
}

\title[Directed density on disjoint sets]{Approximating directed density\\on disjoint vertex sets}
\author{Formal Network Science}
\subjclass[2020]{Primary 05C85, 68Q17. Secondary 68W25, 05C50}
\keywords{Directed densest subgraph, maximum cut, hardness of approximation, semidefinite programming, expander graphs}
\date{}

\begin{document}

\begin{abstract}
Charikar asked how hard it is to find the densest disjoint
groups of senders and recipients in a directed graph. The score
counts arcs from senders to recipients and divides by the
geometric mean of the group sizes. Testing a rational threshold
is NP-complete. In a symmetric network, three missing neighbors
per vertex suffice for hardness, while at most two permit a
polynomial-time algorithm.

A balanced split maximizes the score in a complete symmetric
network. Each missing link across that split costs the same
amount. By grouping vertices into blocks we can recover a
balanced cut from any pair meeting the threshold, even though
the rules permit unequal groups and unused vertices.

We further prove that a $97\%$ guarantee is NP-hard on
regular symmetric expanders of fixed degree. A deterministic
algorithm guarantees $51\%$ on every directed graph with
nonnegative rational arc weights.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

Which groups communicate most densely? Draw an arrow from
Alice to Bob if she has written to him. Counting arrows from senders
$S$ to recipients $T$ favors putting everyone on both lists.
To measure how densely the groups communicate, divide the count
$e_G(S,T)$ by the geometric mean of their sizes.

For a finite directed graph $G$ without parallel arcs, write
\[
 d_G(S,T)=\frac{e_G(S,T)}{\sqrt{|S||T|}},\qquad
 d(G)=\max_{S,T}d_G(S,T),\qquad
 \opt(G)=\max_{S\cap T=\varnothing}d_G(S,T).
\]
An empty side has score zero, and an empty maximum is zero. Loops
do not contribute to $\opt$. In a \emph{symmetric} graph each link
gives an arrow in each direction.

Suppose four people each write to the other three. Taking
everyone twice gives $12/4=3$. With disjoint lists the best split
has two people on each side and scores $4/2=2$.

Charikar~\cite[Section~6, p.~94]{C} gave a polynomial-time
algorithm for $d(G)$ and asked in 2000 about the complexity
of maximizing the score when nobody may play both roles.
The two lists may have different sizes and may leave out
some people.

\subsection{The answer}

Disjointness makes the problem NP-hard even when nearly
everyone is linked to everyone else. On a symmetric network
the missing links across a proposed split measure its loss
in score. As few as three missing neighbors per person can
encode a hard partition problem.

\begin{mainanswer}
Given $G$ and a nonnegative rational $b$, deciding whether
$\opt(G)\ge b$ is NP-complete. For each fixed $k\ge3$ this
holds even for symmetric graphs obtained by deleting a connected
spanning $k$-regular bipartite graph from a complete graph. If the deleted
graph has maximum degree at most two, one can compute the optimum
in polynomial time.
\end{mainanswer}

An exact optimizer would settle the test by comparing its score
with $b$. Since the test is NP-complete, an efficient optimizer
would let us solve every decision problem whose yes answers have
short, efficiently checkable proofs. In symbols, it would imply
$\mathrm{P}=\mathrm{NP}$. This answers Charikar's question.
The boundary in the symmetric case comes from the structure
of the missing links. At maximum degree two they form paths
and cycles that one can scan in order.

\subsection{Extensions}

How much easier is it to get close to the best score? An
\emph{additive} error measures the difference in score. A
\emph{ratio} measures the fraction of the optimum that a pair
achieves. For example, on an even number $N$ of vertices, a
disjoint pair can score as much as $N/2$.

\begin{extension}[Additive error, Section~\ref{sec:additive}]\label{ext:additive}
For every fixed $\varepsilon>0$, estimating $\opt(G)$ within
$O(N^{1-\varepsilon})$ is NP-hard even on regular symmetric
graphs.
\end{extension}

For example, an error allowance of $\sqrt N$ grows with the
network, yet a sufficiently large replication of each vertex
still lets us read off the exact solution of a smaller instance.

Duplication magnifies an additive gap, but it multiplies
the optimum by the same factor. Can one guarantee a fraction
close to one, even with only a fixed number of neighbors
per person?

\begin{extension}[Hardness at fixed degree, Section~\ref{sec:approx}]\label{ext:gap}
For each fixed $\alpha$ with $\alpha_*<\alpha\le1$, where
\[
 \alpha_*=\frac{43+21\sqrt{10}}{47+21\sqrt{10}}
                  =0.964729\ldots,
\]
it is NP-hard to find a pair of score at least $\alpha\opt(G)$
on simple symmetric $D_0$-regular graphs for a constant
$D_0=D_0(\alpha)$. On the orthogonal complement of the constant
vector, every eigenvalue of the adjacency matrix has magnitude
at most $0.51D_0$.
\end{extension}

Thus even a $97\%$ guarantee is hard when every person has the
same fixed number of neighbors. The eigenvalue condition says
that the network is well connected. Hardness persists without
a sparse cut separating large groups.

Charikar's unrestricted problem is polynomial. How much
overlap is needed before the obstruction disappears? One
can limit the number of shared vertices, prescribe it, or
require a minimum.

\begin{extension}[Shared vertices, Section~\ref{sec:overlap}]\label{ext:overlap}
For each $\alpha_*<\alpha\le1$ there is a $\beta>0$ such that the
hardness in Theorem~\ref{ext:gap} persists under either
$|S\cap T|\le k$ or $|S\cap T|=k$, for any polynomial-time
computable $k=k(N)$ with $0\le k\le\beta N$. On symmetric graphs,
for fixed rational $0<\theta<1$ and fixed $\varepsilon>0$,
additive error $O(N^{1-\varepsilon})$ is NP-hard if
$|S\cap T|$ must be at most, exactly, or at least
$\lfloor\theta N\rfloor$.
\end{extension}

Even if a small fraction of people can play both roles, it is
still hard to guarantee $97\%$ of the best score allowed by that
rule. Requiring exactly half the population to play both roles
can encode a hard problem for additive error.

What fraction can we guarantee on every network? The
algorithm below allows the arrows to have different weights,
as when the score counts messages instead of correspondents.

\begin{extension}[A guaranteed fraction, Section~\ref{sec:sdp}]\label{ext:round}
A deterministic polynomial-time algorithm returns disjoint sets
with score at least $0.51\opt(G)$ on every directed graph, including
graphs with nonnegative rational arc weights.
\end{extension}

Even with weights, this guarantees more than half the best possible
score. On a loopless graph, randomly splitting an unrestricted
solution gives a half-score comparison. To improve on that guarantee,
the algorithm accounts for conflicts between the roles from the start.

\subsection{Prior work}

Charikar~\cite[Definition~2]{C} attributes the geometric
normalization to Kannan and Vinay. Charikar's linear program
\cite{C} and the flow algorithm of Khuller and Saha~\cite{KS}
compute $d(G)$ in polynomial time. They use separate copies of a
vertex for the source and destination roles and may select both.
Ma et al.~\cite[Section~10]{Ma} ask about restrictions on the
overlap. In the related problem of Wang~\cite{Wang}, forbidding the
selection of both copies gives the denominator $(|S|+|T|)/2$
up to a constant factor. Charikar's geometric mean can be much
smaller when the sets have unequal sizes.

The passage from Max Cut to a bisection uses the padding
and complementation of Garey, Johnson and
Stockmeyer~\cite[Theorem~1.3]{GJS}. The next step here is
to enforce that bisection inside an optimization which permits
both unequal sets and unused vertices. The approximation
lower bound uses a cut gap, with a separate implication
from the preprint input in~\eqref{eq:optimalinput}.

\subsection{Proof strategy}

In a complete symmetric graph on $2M$ vertices the score of a
disjoint pair is $\sqrt{|S||T|}\le M$. Equality requires a
\emph{bisection}, a partition into equal halves. Each missing
link across a bisection costs exactly $1/M$ in score. The proof
of the main theorem encodes a cut problem in these missing links.
It has to rule out taking unequal sides or leaving people out
to avoid paying for a cut. Large blocks force a nearly optimal
pair to encode a genuine bisection. For a bounded number of
missing links per vertex, rows inside each block enforce the
same rule. With at most two missing neighbors the missing links
form paths and cycles, which can be processed in order.

Section~\ref{sec:additive} enlarges an additive gap by duplicating
vertices. Duplication preserves ratios, so Section~\ref{sec:approx}
uses a different construction for Theorem~\ref{ext:gap}. It turns
the largest fraction of edges crossing a cut into a density score,
paying a fixed offset to control imbalance and omissions.
Section~\ref{sec:overlap} separates the contribution of shared
vertices. In Section~\ref{sec:sdp}, opposite vectors represent
conflicting roles. A hyperplane can select at most one of them.
Mixing thresholds gives the gain over $1/2$, and conditional
expectations make the choices deterministic.

\section{Proof of the main theorem}\label{sec:proof}

The reduction starts with Max Cut, which asks whether one can
partition a graph so that at least a given number of edges cross
the partition. We first allow the number of missing neighbors to
grow. This gives the basic reduction and the exact score used
in Section~\ref{sec:additive}. We then enforce the fixed degree
condition and give the algorithm for the remaining case.

\subsection{Encoding a bisection}

Let $H$ be a directed graph on $V$ with $n=2a$ vertices, $a\ge1$.
Write $\comp X=V\setminus X$. For a bisection, so that $\abs X=a$,
call $e_H(X,\comp X)$ its cost. In a symmetric graph this counts each
crossing undirected edge once. Put
\[
 L=2n(n+1),\qquad M=aL,\qquad
 D=V\times(V\cup\{*\})\times\{0,1\},\qquad *\notin V.
\]
The graph $G$ has vertex set $V\times D$. Its block at $u$ is
$\{u\}\times D$, of size $L$. Write $[X]=X\times D$.

Start with all arcs between different blocks. For every arc $uv$
in $H$ and $i\in\{0,1\}$ call $x=(u,v,*,i)$ active. From $x$ omit
the arc to $(v,u,*,i)$ and insert one to $(u,v,*,1-i)$, its mate.
For a loop the omitted arc was absent to begin with. Every vertex
has at most one out-neighbor and at most one in-neighbor in its own
block. The undirected case has a useful extra property.

\begin{lemma}\label{lem:regular}
If $H$ is loopless and symmetric then $G$ is loopless, symmetric
and regular of degree $(n-1)L$.
\end{lemma}
\begin{proof}
For every edge $uv$ of the undirected graph, the two active vertices
at $u$ indexed by $v$ and the two at $v$ indexed by $u$ lose the
matching between like signs. Each pair in the same block gains its
internal edge instead. The affected vertices are disjoint for
different edges of $H$, so every degree is preserved.
\end{proof}

\subsection{Near the upper bound}

A disjoint pair with side sizes $s,t$ has $s+t\le2M$ and at most
$st$ arcs. Write $q$ for the number of missing ordered pairs from
the first side to the second.

\begin{lemma}\label{lem:deficit}
Let $s,t$ be positive integers, $e+q=st$ with $e,q$ nonnegative
integers, and $s+t\le2M$. For nonnegative integers $M,B$ suppose
\[
 4B<M,\qquad M^2\le2B+M\frac{e}{\sqrt{st}}.
\]
Then $s+t=2M$, $q\le2B$ and $M^2\le st+4B$.
\end{lemma}
\begin{proof}
Set $z=\sqrt{st}$ and $d=e/z$. Since $d\le z\le(s+t)/2\le M$,
\[
 2B\ge M(M-d)=M(M-z)+M q/z\ge M(M-z)+q.
\]
Omitting a vertex would give $M-z\ge1/2$, a contradiction.
Moreover $M^2-st=(M+z)(M-z)\le4B$.
\end{proof}

\begin{lemma}\label{lem:blocks}
If $S,T$ partition $G$ and $2q+2<L$, then $S=[X]$ and
$T=[\comp X]$ for some $X\subseteq V$.
\end{lemma}
\begin{proof}
In a split block choose $x\in S$ and $y\in T$. The arcs from $x$
miss all but at most one of the block's vertices in $T$, so there are
at most $q+1$ such vertices. At most $q+1$ are in $S$, by counting
arcs into $y$. This contradicts the block size.
\end{proof}

\begin{lemma}\label{lem:cost}
For $S=[X]$, $T=[\comp X]$ one has $q=2e_H(X,\comp X)$.
\end{lemma}
\begin{proof}
Every potential arc goes between different blocks. Each missing arc
uniquely specifies an arc $uv$ from $X$ to $\comp X$ and a sign $i$
through its tail $(u,v,*,i)$. Each such choice gives a missing arc
to $(v,u,*,i)$.
\end{proof}

\begin{theorem}\label{thm:reduction}
For any integral budget $0\le B\le a^2$,
\[
 \opt(G)\ge M-\frac{2B}{M}
 \quad\Longleftrightarrow\quad
 H\text{ has a bisection of cost at most } B.
\]
\end{theorem}
\begin{proof}
The choice of $L$ ensures $4B+2<L\le M$. Suppose a disjoint pair
meets the threshold. By Lemma~\ref{lem:deficit} the pair is a
partition, $q\le2B$, and $M^2-st\le4B$. As $2q+2<L$,
Lemma~\ref{lem:blocks} gives $S=[X]$ and $T=[\comp X]$. If $\abs X\ne a$
then $\abs{s-M}\ge L$, whereas
\[
 (s-M)^2=M^2-st\le4B<L^2.
\]
Thus $\abs X=a$. Lemma~\ref{lem:cost} gives the desired cost bound.
Conversely a bisection of cost $c\le B$ yields a disjoint pair with
$s=t=M$ and $e=M^2-2c$, as required.
\end{proof}

In particular, let $c_*$ be the minimum bisection cost. Since the
cost of any bisection is at most $a^2$, the proof at $B=c_*$
identifies every maximizer. The maximizing pairs are exactly the
ordered sides of minimum bisections expanded into whole blocks, and
\[
 \opt(G)= M-2c_*/M.
\]
For $a=1$ one has $L=M=12$. On symmetric input the single possible
edge changes the optimum from $12$ to $12-1/6$.

\subsection{Integer certificates and Max Cut}

\begin{lemma}\label{lem:squared}
For integers $p\ge0$, $q_0>0$, there exists a disjoint nonempty
pair of score at least $p/q_0$ if and only if such a pair satisfies
\[
 p^2|S||T|\le q_0^2e_G(S,T)^2 .
\]
\end{lemma}
\begin{proof}
Clear denominators and square the nonnegative quantities.
\end{proof}

The first step uses the construction of Garey, Johnson and
Stockmeyer~\cite[Theorem~1.3, pp.~242--243]{GJS}. They pad the
graph with isolated vertices and take its complement for a
bisection problem with two designated vertices on opposite
sides. Here no vertices need to be designated.

\begin{theorem}\label{thm:maxCut}
Let $F$ be a simple undirected graph of order $a\ge1$ and
$0\le k\le a^2$ an integer. Form $H$ by adding $a$ isolated vertices,
taking the simple complement, and replacing each edge by opposite arcs.
Then $G$ constructed from $H$ is simple symmetric, regular of degree
$(2a-1)L$, and of order $2M$ with $M=4a^2(2a+1)>0$.
It passes the integer test of Lemma~\ref{lem:squared} for
\[
 p=M^2-2(a^2-k),\qquad q_0=M
\]
if and only if $F$ has a cut of size at least $k$.
\end{theorem}
\begin{proof}
The degree follows from Lemma~\ref{lem:regular} and the order from
the definition of $L$. Each cut of $F$ extends to a bisection of the
padded graph by distributing isolates. Conversely each bisection
restricts to a cut of $F$ of the same size. Complementation replaces
a bisection size $j$ by $a^2-j$. Apply Theorem~\ref{thm:reduction}
with $B=a^2-k$ and then Lemma~\ref{lem:squared}.
\end{proof}

Simple Max Cut is NP-complete~\cite[Theorem~1.2]{GJS}. The adjacency
matrix of $G$ is writable in polynomial time. A proposed pair can
be verified in polynomial time, with orders below two decided
directly. This proves NP-completeness on regular symmetric graphs.
Even the exact squared optimum on $N$ vertices belongs to a polynomial
list, given by $e^2/(st)$ for $1\le s,t\le N$, $0\le e\le N^2$.
Binary search on the list uses $O(\log N)$ calls to an NP oracle
for squared thresholds.

\subsection{A fixed number of missing neighbors}

There is a sharp transition for symmetric inputs close to complete.
Deleting at most two neighbors per vertex leaves a polynomial
problem. Deleting exactly three at every vertex gives NP-completeness,
even if the deleted edges form a connected bipartite graph. We give
short reductions from regular bisection first, then a direct
construction that imposes bipartiteness and preserves every optimizer.

For an undirected graph $J$ of order $2M$ write $G=\overline J$,
with each edge of the complement represented by both arcs. Given
a disjoint pair of positive sizes $s,t$, put
\[
 u=2M-s-t,\qquad d=|s-t|/2,\qquad z=\sqrt{st},\qquad q=e_J(S,T).
\]
The following estimate accounts separately for omissions and imbalance.
\begin{equation}\label{eq:omission}
 M(M-d_G(S,T))
 = M(M-z)+Mq/z
 \ge q+\frac{Mu}4+\frac{d^2}2.
\end{equation}
Indeed $M(M-z)\ge(M^2-z^2)/2$ and
$M^2-z^2=Mu-u^2/4+d^2$ with $u\le2M$.

Let $H$ be simple $k$-regular on $2a$ vertices, $k\ge3$ and
$M=ak\ge12$. The \emph{darts} at $v$ are the pairs $(v,w)$ for
its neighbors $w$. Form $J$ by making the darts at each vertex
a clique and matching every dart with its reverse.

\begin{lemma}\label{lem:cliqueLoss}
For every disjoint pair with nonempty sides in $G$ there is a
bisection of $H$ of cost at most $M(M-d_G(S,T))+1/2$.
\end{lemma}
\begin{proof}
Round each clique to the side with more of its darts, breaking ties
arbitrarily. Let $b$ be the sum of the minority counts and write
$q=q_0+q_1$ for the crossings within cliques and on matching edges,
respectively. Then $2b\le q_0+u$. In each clique the product of
the counts is at least twice their minimum unless both are one,
in which case there is an unused dart.

Moving from the original pair to this assignment puts $b+u$ darts
on sides to which they did not belong. If the larger side has $a+p$
cliques then $M+kp\le\max(s,t)+b+u$. Move any $p$ of these cliques
to the other side, at a cost of at most $kp$ further darts.
Each matching edge crossing the final cut that did not cross the
original pair uses at least one of these darts. This gives a
bisection of cost at most
\[
 q_1+b+u+kp\le q_1+2b+2u+d\le q+3u+d.
\]
Apply \eqref{eq:omission} and $d-d^2/2\le1/2$.
\end{proof}

\begin{theorem}\label{thm:cliqueThreshold}
The complement $G$ is simple regular of degree $2M-k-1$ on $2M$
vertices. For each integer $0\le B\le M^2$ it passes the test
of Lemma~\ref{lem:squared} with $p=M^2-B$, $q_0=M$ exactly when
$H$ has a bisection of cost at most $B$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:squared} we have to test for score at least
$M-B/M$. Each dart has $k-1$ neighbors in its clique and one outside in $J$.
A bisection of cost $b$ lifts to whole cliques of score $M-b/M$.
In the converse direction Lemma~\ref{lem:cliqueLoss} gives cost
at most $B+1/2$, hence at most $B$.
\end{proof}

For connected cubic graphs Jel\'inek, Jel\'inkov\'a and
Kratochv\'il~\cite[Lemma~1]{JJK} relate minimum bisection to
ordinary Max Cut of the complement by moving a boundary vertex.
The geometric normalization rewards unequal sides. A half-unit
allowance lets us use the same move here.

\begin{theorem}\label{thm:subcubic}
Let $J$ be connected of maximum degree at most three on $2M$ vertices
with $M\ge12$. For each integer $0\le B\le M^2$ the complement $G$
passes the test of Lemma~\ref{lem:squared} for $p=M^2-B$, $q_0=M$
if and only if $J$ has a bisection of cost at most $B$.
\end{theorem}
\begin{proof}
Take a pair passing the test. Lemma~\ref{lem:squared} gives
$M(M-d_G(S,T))\le B$. Assume $s\ge t$. Complete the pair to a partition with larger side
of size $\max(s,M)$ by distributing the omitted vertices. This adds
at most $3u$ crossing edges of $J$. While the larger side has more
than $M$ vertices, move one of its vertices adjacent to the other
side. Connectivity permits the move, and it gains at most one crossing
edge since it loses at least one and adds at most two. There are at
most $d$ moves. The cost is at most $q+3u+d$, which by
\eqref{eq:omission} is at most $M(M-d_G(S,T))+1/2$.
Use integrality for the forward direction and a bisection directly
for the converse.
\end{proof}

In both reductions the minimum bisection cost is
$\lceil M(M-\opt(G))\rceil$, with a margin of half a unit on the
lower side. Together with the hardness of cubic minimum
bisection~\cite{BCLS,JJK}, these results give the degree-three
obstruction. The construction below needs only Simple Max Cut.

\subsection{When the deleted graph is bipartite}

Let $H$ be any simple symmetric graph on $V$, $|V|=2a\ge2$.
Form a block of $m$ rows of $m$ points at every vertex. For
$X\subseteq V$ write $[X]$ for all points in its blocks.
Require the following properties of the simple undirected graph
$J$ on these points.
\begin{itemize}
\item Each nontrivial cut of a row crosses at least two edges
within the row.
\item Each pair of distinct rows of one block has an edge between
them. Each row has at most one edge to a different block.
\item The number of edges between $[X]$ and $[\comp X]$ is
$2e_H(X,\comp X)$ for every $X\subseteq V$.
\end{itemize}

\begin{lemma}\label{lem:rowConstruction}
For $k\ge3$ and $m=2w$ with $w\ge\max(k,|V|)$, such a graph $J$
can be chosen $k$-regular and bipartite. It is connected when $H$ is.
\end{lemma}
\begin{proof}
Index both the rows of a block and the points of a row by
$R=\{0,\ldots,w-1\}\times\{0,1\}$. The last bit of a point
is its color. Within each row join $(i,1)$ to
$(i+j\bmod w,0)$ for $0\le j\le k-2$. This gives degree $k-1$.
The shifts zero and one give a Hamilton cycle, so any split costs
at least two edges.

We add a perfect matching. For each row $r$ designate the point
indexed by $r$ as its port. The other $m-1$ points match to the other
rows of the block, one per row, always between opposite colors.
For an explicit assignment, write $r=(i,b)$ and $s=(j,c)$, and let
$\oplus$ denote addition modulo two. The point of $r$ for $s$ is
\[
 \sigma_r(s)=
 \begin{cases}
 (j,c),&i=j,\\
 (j,b\oplus c\oplus\ind_{\{i<j\}}),&i\ne j .
 \end{cases}
\]
For fixed $r$ this permutes $R$ and fixes $r$.
For $r\ne s$ the points $\sigma_r(s)$ in $r$ and $\sigma_s(r)$
in $s$ have opposite colors. Match them.

There are $w$ ports of each color per block. Assign distinct
indices in $\{0,\ldots,w-1\}$ to the vertices of $H$.
For each edge $uv$ match the ports indexed by $v$ at $u$ to
those indexed by $u$ at $v$, in opposite colors. Pair any unused
index's two ports within its block. Each new edge goes between
different rows and the matching meets every point once. This proves
all the degree and cut claims. A block is connected by its row
cycles and the edges between rows. The connections between blocks
give the last assertion.
\end{proof}

Put $G=\overline J$, $M=am^2$. The argument below uses only the
listed properties of $J$ and works for any row size $m$.

\begin{lemma}\label{lem:rowRound}
Let $B\ge0$ be an integer with $5B<m$. If a disjoint pair with
nonempty sides has score at least $M-2B/M$ in $G$, there is a
bisection $X$ of $H$ of cost at most $B$. If this cost is $B$
then $S=[X]$ and $T=[\comp X]$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:deficit} the pair is a partition,
$q=e_J(S,T)\le2B$ and $(s-M)^2\le4B$. Write $b$ for the number
of split rows. Since each split costs at least two, $b\le B$.
Each block contains an intact row. If some block had intact rows
on both sides, fix one on each side. Every intact row in the block
would have an edge to the fixed row opposite it. Counting a crossing
edge at most twice would give $m\le b+2q\le5B$.

Assign all rows of each block to the common side of its intact rows.
The resulting left side $[X]$ has size within
$bm+2B<m^2$ of $M$, so $|X|=a$. Rounding removes all crossings
inside blocks, including at least $2b$ within split rows. It creates
at most $b$ crossings between blocks since each split row has at
most one external edge. Thus
$2e_H(X,\comp X)+b\le q\le2B$. Equality of the cost with $B$
forces $b=0$.
\end{proof}

\begin{theorem}\label{thm:rowGap}
Under these hypotheses, if $J$ is $k$-regular and bipartite, then
$G$ is simple regular of degree $2M-k-1$ on $2M$ vertices with
bipartite complement. It passes the test of Lemma~\ref{lem:squared}
for $p=M^2-2B$, $q_0=M$ if and only if $H$ has a bisection of cost
at most $B$.
\end{theorem}
\begin{proof}
Each vertex loses $k$ neighbors from the complete graph.
Lemma~\ref{lem:squared} converts the test to the threshold $M-2B/M$.
Use Lemma~\ref{lem:rowRound} in one direction. In the other, a
bisection of cost $b$ gives $M^2-2b$ arcs across the two lifted sides.
\end{proof}

\begin{theorem}\label{thm:fixedDegree}
Let $F$ be simple of order $a\ge1$, $k\ge3$, $0\le b\le a^2$
integers, and $w=3a^2+k$, $M=a(2w)^2$.
There is a simple symmetric $(2M-k-1)$-regular graph $G$ of order
$2M$ whose complement is connected, bipartite and $k$-regular,
such that the test at $p=M^2-2(a^2-b)$, $q_0=M$ succeeds exactly
when $F$ has a cut of size at least $b$.
\end{theorem}
\begin{proof}
Add $a$ isolates to $F$ and take the complement $H$.
Every added vertex is universal, so $H$ is connected.
Since the isolates can balance any cut of $F$, the bisection
budget in $H$ is $B=a^2-b$. Use Lemma~\ref{lem:rowConstruction}
and Theorem~\ref{thm:rowGap}, since $w\ge2a$ and $2w>5B$.
\end{proof}

For fixed $k$ this construction is polynomial in $a$.
At minimum bisection cost $c_*$, Lemma~\ref{lem:rowRound} identifies
all optimizers and yields $\opt(G)=M-2c_*/M$. Equivalently
$J$ has minimum bisection cost $2c_*$, with every minimum bisection
made of whole blocks.

\subsection{The algorithm for paths and cycles}

For the algorithmic side, if $J$ has maximum degree at most two,
scan its paths and cycles in order. Give each vertex a label
$S,T$ or unused. At each step store, for each pair of running side
sizes and each choice of first and last labels in the current
component, the minimum number of edges of $J$ with ends labeled
$S,T$ in either order. Appending a label charges the preceding edge,
and closing a cycle charges its final edge. At a component boundary
minimize over the endpoint labels and retain the sizes. The table
enumerates exactly the attainable size pairs with their minimum
losses. For $N$ vertices it takes $O(N^3)$ operations. Maximize
$(st-q)/\sqrt{st}$ over positive terminal sizes using their stored
losses $q$, or return zero if there is no such size pair. Compare
scores exactly by comparing their squares.

Together, Lemma~\ref{lem:squared}, Theorem~\ref{thm:fixedDegree}
and this algorithm prove the main theorem.

\section{Additive error by duplicating vertices}\label{sec:additive}
To prove Theorem~\ref{ext:additive}, we need a way to enlarge the
gap between successive scores without introducing better solutions.
Using the same random copy of each vertex to project both sides
keeps the projected sets disjoint.

\subsection{Uniform duplication}

For a graph $H$ on a finite set $V$ and a finite set $C$
of size $r$, form $H^{(r)}$ on $V\times C$ by replacing an arc
$uv$ by all arcs from copies of $u$ to copies of $v$. For
$f\colon V\to C$ put $S_f=\{u:(u,f(u))\in S\}$ and define $T_f$
in the same way. Write $K=r^{\abs V}$.

\begin{lemma}\label{lem:sample}
If $H$ is loopless, then for $S,T\subseteq V\times C$
\[
 r\sum_f\abs{S_f}=K\abs S,\qquad
 r^2\sum_f e_H(S_f,T_f)=K e_{H^{(r)}}(S,T).
\]
\end{lemma}
\begin{proof}
If $C$ is empty both identities reduce to $0=0$. Otherwise
a uniform function selects a given copy with probability $1/r$.
An arc uses distinct base vertices, so its specified pair of copies
is selected with probability $1/r^2$. Sum these probabilities.
\end{proof}

\begin{theorem}\label{thm:scaling}
For loopless $H$, $r\ge1$ and $d\ge0$, one has $\opt(H^{(r)})\le rd$
if and only if $\opt(H)\le d$. In particular,
$\opt(H^{(r)})=r\opt(H)$.
\end{theorem}
\begin{proof}
Lifting disjoint sets to all their copies multiplies their sizes
by $r$ and the arc count by $r^2$. This proves the forward implication.
Conversely let $\opt(H)\le d$. A disjoint pair $S,T$ projects to
disjoint sets $S_f,T_f$ for every $f$. By Lemma~\ref{lem:sample}
and Cauchy's inequality,
\[
 \frac{K}{r^2}e_{H^{(r)}}(S,T)
 \le d\sum_f\sqrt{\abs{S_f}\abs{T_f}}
 \le d\sqrt{\sum_f\abs{S_f}\sum_f\abs{T_f}}
 =\frac{Kd}{r}\sqrt{\abs S\abs T}.
\]
An empty projected side contributes zero.
\end{proof}

The loopless hypothesis matters. Duplicating a loop creates arcs
between distinct copies of the same vertex. For the single loop on
one vertex, duplication with $r=2$ changes the optimum from zero
to one. The use of the same function for both roles is equally
important, since two independent choices at a vertex might place it
on both projected sides.

\subsection{Additive approximation}
Fix $\varepsilon>0$. Take the graph of Theorem~\ref{thm:maxCut},
where $M=4a^2(2a+1)$, and duplicate each vertex $r=a^p$ times
for a fixed positive integer $p$ satisfying
$(p+3)\varepsilon>6$. Regularity and symmetry persist. On the
resulting $N=2Mr=\Theta(a^{p+3})$ vertices, distinct possible
minimum costs give optimum values separated by at least
\[
 \frac{2r}{M}=\Theta(a^{p-3}),\qquad
 \frac{2r/M}{N^{1-\varepsilon}}
 =\Theta(a^{(p+3)\varepsilon-6}).
\]
Thus the separation exceeds twice any prescribed error bound
$C_0N^{1-\varepsilon}$ for all sufficiently large $a$. A polynomial
algorithm giving a value within that two-sided error would recover
$c_*$ by rounding, with the bounded exceptional sizes handled by
exhaustive search. A feasible pair of that quality would suffice
as well, by comparing squared scores to squared midpoints.
Unless $\mathrm{P}=\mathrm{NP}$ such algorithms cannot exist.
A fully polynomial time approximation scheme is ruled out too,
since relative loss $1/N$ gives absolute loss at most $1/2$.

This proves Theorem~\ref{ext:additive}.

\section{Hardness of approximation at fixed degree}\label{sec:approx}
We prove Theorem~\ref{ext:gap} by transferring a gap for Max Cut,
realizing the weighted construction by a simple graph and choosing
the parameters of the reduction. Put
\[
 \msc=\frac{\sqrt{10}-3}{4},\qquad \off=\frac12+\msc,\qquad
 \alpha_*=\frac{16/21+\off}{17/21+\off}.
\]
The last ratio equals the constant in Theorem~\ref{ext:gap}.
An $\alpha$-approximation returns a feasible solution of value at
least $\alpha$ times the optimum.

\subsection{Transferring a cut gap to disjoint density}\label{sec:calibrate}

The exact construction works near the largest possible score for
its order. To obtain a constant factor gap we will instead encode the
fraction of edges cut, with an additive offset independent of the
input. First allow real edge weights. For a matrix $H$ on a finite
set $V$, write $H(S,T)=\sum_{i\in S,j\in T}H_{ij}$. We use
\emph{stochastic} for a symmetric nonnegative matrix with row sums
one. The order is $N=|V|$, and $J$ denotes the matrix with entries
$1/N$. Statements involving normalization by $N$ use $N>0$.

\subsubsection{Completing partial cuts}

\begin{lemma}\label{lem:roundCut}
If $H$ has zero diagonal and $x\in[0,1]^V$, some $X\subseteq V$ satisfies
$x^{\mathsf T}H(\mathbf1-x)\le H(X,\comp X)$.
\end{lemma}
\begin{proof}
The form is affine in each coordinate separately. Move each coordinate
in turn to an endpoint without decreasing the value.
\end{proof}

\begin{lemma}\label{lem:completion}
For a stochastic $H$ with zero diagonal and disjoint $S,T$ of sizes
$s,t$ there is a set $X$ with
\[
 H(X,\comp X)\ge H(S,T)+(N-s-t)/4 .
\]
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:roundCut} use $x_i=1$ on $S$, $x_i=0$ on $T$,
and $x_i=1/2$ elsewhere. An unordered edge incident with the
remaining set $U$ contributes half its weight, whether one or both
endpoints are in $U$. The total weight of such edges is at least
$|U|/2$ by regularity.
\end{proof}

\subsubsection{The matching weight}

Let $R$ be another stochastic matrix and put
\[
 W=H+J+\mu R,\qquad
 \mathcal M=\{\mu\ge0:16(1+\mu)(1/2+\mu)\ge9\}.
\]
In the construction $R$ will be a perfect matching.
The term $J(S,T)=st/N$ rewards large products $st$, whereas
$R(S,T)\le\min(s,t)$ limits the benefit of unequal sides.

\begin{lemma}\label{lem:coefficient}
$\mathcal M=[\msc,\infty)$.
\end{lemma}
\begin{proof}
For $\mu\ge0$ the quadratic inequality is $(4\mu+3)^2\ge10$.
\end{proof}

\begin{lemma}\label{lem:calibration}
For real $0\le s\le t$, $s+t\le N$, $e\le s$, $\mu\in\mathcal M$
and $b=\sqrt{st}$,
\[
 Ne+st+N\mu s
 \le \left(2e+\frac{N-s-t}{2}+N(1/2+\mu)\right)b .
\]
\end{lemma}
\begin{proof}
The right side minus the left side factors as
\[
 (N-2b)(s-e)+(b-s)
 \left((1+\mu)(N-s-t)+(1+\mu)s+(1/2+\mu)t-\tfrac32b\right).
\]
The bracket is nonnegative by the arithmetic and geometric mean
inequality and the definition of $\mathcal M$.
\end{proof}

\begin{theorem}\label{thm:transfer}
Suppose $H,R$ are stochastic, $H$ has zero diagonal, $\mu\in\mathcal M$
and $2H(X,\comp X)\le\gamma N$ for every $X$. For all disjoint $S,T$,
\[
 W(S,T)\le(\gamma+1/2+\mu)\sqrt{|S||T|}.
\]
\end{theorem}
\begin{proof}
By symmetry let $s=|S|\le t=|T|$ and set $e=H(S,T)\le s$.
Lemma~\ref{lem:completion} gives $2e+(N-s-t)/2\le\gamma N$.
Bound $R(S,T)$ by $s$ and apply Lemma~\ref{lem:calibration}.
\end{proof}

\begin{lemma}\label{lem:attainment}
For arbitrary matrices $H,R$ and real $\mu,\gamma$, if
$2|X|=N$, $2H(X,\comp X)=\gamma N$ and $R(X,\comp X)=|X|$, then
\[
 W(X,\comp X)=(\gamma+1/2+\mu)\sqrt{|X||\comp X|}.
\]
\end{lemma}
\begin{proof}
Each side has size $N/2$, and the uniform term contributes $N/4$.
\end{proof}

\begin{lemma}\label{lem:triangle}
For $\mu<\msc$ there is a real $1<t<2$ such that
\[
 \left(\frac2{1+t}+\frac12+\mu\right)\sqrt t
 <1+\frac{t}{1+t}+\mu .
\]
\end{lemma}
\begin{proof}
Take $\sqrt t=(\sqrt{10}+1)/3$. Equality holds at $\mu=\msc$
by substitution, and the left side decreases faster as $\mu$ decreases.
\end{proof}

\subsubsection{From an arbitrary loopless graph to a balanced cut}

Say that $H,R$ \emph{realize} $\gamma$ when they satisfy the
stochastic, diagonal and cut hypotheses of Theorem~\ref{thm:transfer}
and admit a set $X$ as in Lemma~\ref{lem:attainment}.
Let $F$ be a loopless undirected multigraph with at least one edge.
Write $\mc(F)$ for the maximum fraction of its edges crossing a cut.
Replace each edge occurrence by the same positive number of copies.
Each copy supplies a dart at each endpoint. On the set $I$ of darts
let $\tau$ interchange opposite darts, and let $v(i)$ be the vertex
of dart $i$. The darts at a vertex form its \emph{cloud}. Isolated
vertices have no darts and can be ignored.

Let $P_0$ average over each cloud and $B_0$ be the permutation
matrix of $\tau$. On $V=\{0,1\}\times I$ let $P$ and $B$ act by
$P_0$ and $B_0$ separately on each sheet, and let $R$ swap the
sheets at every dart.

\begin{theorem}\label{thm:dartProfile}
$H=PBP$ and $R$ realize $\gamma=\mc(F)$. More generally this holds
for any fixed-point-free involution $\tau$ on a finite dart set with
$v(i)\ne v(\tau i)$, where opposite pairs define the edge occurrences.
\end{theorem}
\begin{proof}
The matrices are stochastic, and $H$ has zero diagonal because
$\tau$ sends a dart to a different cloud. For any set of darts on
one sheet put $x_u$ equal to the fraction of the cloud at $u$ that
is selected. The weight across this cut in $P_0B_0P_0$ is
\[
 \sum_{i\in I}x_{v(i)}(1-x_{v(\tau i)}) .
\]
By Lemma~\ref{lem:roundCut} on the vertex multiplicity matrix, this
is bounded by $\gamma |I|/2$. Summing over the sheets gives the
cut bound. Take all clouds on one side of a maximum cut on the
first sheet, and the complementary clouds on the second. Exactly
one endpoint of every matching edge is selected. Both sheet bounds
are attained.
\end{proof}

This construction explains the value of $\msc$. For $0\le\mu<\msc$,
choose a rational $t$ as in Lemma~\ref{lem:triangle} by continuity.
Use a triangle on $A,B,C$ with edge weights
$(3-t)/2$ on $AB$ and $(t-1)/2$ on each other edge. Clear denominators
and use parallel edges. The degrees are proportional to $1,1,t-1$,
so $\gamma=2/(1+t)$. Take the cloud of $A$ on the first sheet
and of $B$ on the second, with all remaining darts on the other
side of the cut. Its sizes are in ratio $1:t$. Both $H$ and $R$
send all the mass of the smaller side to the larger. Its score is
$(1+t/(1+t)+\mu)/\sqrt t$, strictly greater than the balanced
value. Thus the coefficient is sharp for this choice of $H,J,R$.

\subsection{A simple regular graph of fixed degree}\label{sec:sparse}

Use $\|\cdot\|$ for the operator norm on Euclidean space. All matrices
in a product have compatible index sets. We first replace the
averages by sparse matrices, then remove parallel edges. The error
must hold on the scale $\sqrt{|S||T|}$ even for very small rectangles.

\begin{lemma}\label{lem:robust}
If $\|A-B\|\le\delta$, then
$|A(S,T)-B(S,T)|\le\delta\sqrt{|S||T|}$ for all $S,T$.
\end{lemma}
\begin{proof}
Test against the two indicator vectors and use Cauchy's inequality.
\end{proof}

\begin{lemma}\label{lem:replacement}
Let $A,P,B$ be stochastic, $\|A-P\|\le\delta$, $\|E-J\|\le\delta$.
For any matrix $R$ and real $\mu$,
\[
 \|(ABA+E+\mu R)-(PBP+J+\mu R)\|\le3\delta .
\]
\end{lemma}
\begin{proof}
Stochastic matrices are contractions by Jensen's inequality and
the column sums. Write $ABA-PBP=(A-P)BA+PB(A-P)$.
\end{proof}

In the dart construction $A$ is a normalized expander walk inside
each cloud and $E$ a normalized expander walk on the whole of $V$.
The local step, reversal and local step in $ABA$ are the zig-zag
product of Reingold, Vadhan and Wigderson~\cite{RVW} with a separate
local walk for each cloud. The two-sided norm estimate allows
the cloud sizes to vary.

\subsubsection{Replacing parallel edges}

Let $\mathbb F$ be a finite field of order $q$ and put
$Y=\mathbb F^2$. For $c\in\mathbb F$ let $C_c$ be the zero-one matrix
on $Y$ whose entry at $(x,y),(u,v)$ is one if
\begin{equation}\label{eq:plane}
 y+v-xu=c .
\end{equation}
These are incidence matrices between points and lines of finite
slope. The shift by $c$ makes their supports pairwise disjoint.

\begin{lemma}\label{lem:incidence}
Each $C_c$ has row sum $q$ and $\|C_c-qJ_Y\|\le\sqrt q$, where
$J_Y$ averages on $Y$.
\end{lemma}
\begin{proof}
For each $u$ there is one choice of $v$. Two rows with distinct
first coordinates have one common entry equal to one, and distinct
rows with the same first coordinate have none. By symmetry,
\[
 C_c^2=qI+\mathbf1\mathbf1^{\mathsf T}
             -\operatorname{diag}_{x\in\mathbb F}(\mathbf1_q\mathbf1_q^{\mathsf T}).
\]
On vectors of sum zero the last term can only decrease the quadratic
form. Both $C_c$ and $qJ_Y$ act by $q$ on constants.
\end{proof}

Let $L_{ij}=L_{ji}\subseteq\mathbb F$ be labels with
$L_{ii}=\varnothing$, $M_{ij}=|L_{ij}|$ and $\sum_j M_{ij}=D$.
Replace each site by a copy of $Y$. Between fibers $i$ and $j$ use
the block $\sum_{c\in L_{ij}}C_c$, writing $G$ for the resulting graph
and $A_G$ for its adjacency matrix.

\begin{lemma}\label{lem:simplicity}
$G$ is simple symmetric and $Dq$-regular.
\end{lemma}
\begin{proof}
The left side of \eqref{eq:plane} is symmetric in the two points
and determines a unique label. The diagonal blocks vanish, and
each label contributes $q$ neighbors to each point.
\end{proof}

\begin{theorem}\label{thm:fiberError}
$\|A_G-qM\otimes J_Y\|\le D\sqrt q$.
\end{theorem}
\begin{proof}
Test the difference against vectors with fiber restrictions $f_i,g_j$.
By Lemma~\ref{lem:incidence} its bilinear form is bounded in absolute
value by
\[
 \sqrt q\sum_{i,j} M_{ij}\|f_i\|_2\|g_j\|_2
 \le D\sqrt q\,\|f\|_2\|g\|_2 .
\]
The last inequality is Cauchy's inequality with weights $M_{ij}$,
using both sets of marginal sums.
\end{proof}

\begin{lemma}\label{lem:inflation}
If $\|H-R\|\le\delta$ and $Y$ is finite and nonempty, then
$\|H\otimes J_Y-R\otimes J_Y\|\le\delta$.
\end{lemma}
\begin{proof}
The tensor acts on vectors constant within fibers by the original
matrix, under the isometric identification using normalized
constant vectors, and vanishes on the orthogonal complement.
\end{proof}

\begin{lemma}\label{lem:blockCut}
If $H$ has zero diagonal and $2H(X,\comp X)\le\gamma N$ for every $X$,
then every cut in $H\otimes J_Y$ has twice its weight at most
$\gamma N|Y|$.
\end{lemma}
\begin{proof}
If $x_i$ is the fraction selected in the $i$th fiber, the weight is
$|Y|x^{\mathsf T}H(\mathbf1-x)$. Apply Lemma~\ref{lem:roundCut}.
\end{proof}

\subsubsection{Uniform bounds for the output}

Call a graph \emph{bounded by $[l,u]$} if every disjoint pair has
$e_G(S,T)\le u\sqrt{|S||T|}$ and some bisection satisfies the reverse
inequality with $l$ in place of $u$. Write $\Lambda(G)$ for the
operator norm of a regular symmetric adjacency matrix on the
orthogonal complement of the constants.

\begin{theorem}\label{thm:transferGap}
Assume the hypotheses of Lemma~\ref{lem:replacement}.
Suppose $PBP,R$ realize $\gamma$ and $\mu\in\mathcal M$. Suppose $d\ge0$ and
the labels above give
\[
 M=d(ABA+E+\mu R).
\]
Set $w=dq$, $\epsilon=3w\delta+D\sqrt q$, and $a=\gamma+1/2+\mu$.
Then $G$ is simple symmetric, $Dq$-regular, bounded by
$[wa-\epsilon,wa+\epsilon]$, and satisfies
$\Lambda(G)\le w(1+\mu)+\epsilon$.
\end{theorem}
\begin{proof}
Simplicity and regularity follow from Lemma~\ref{lem:simplicity}.
Write $H=PBP$ and $W=H+J+\mu R$. By Theorem~\ref{thm:fiberError}
and Lemmas~\ref{lem:replacement} and~\ref{lem:inflation},
\[
 \|A_G-wW\otimes J_Y\|\le D\sqrt q+3w\delta .
\]
The matrices $H\otimes J_Y,R\otimes J_Y$ realize $\gamma$ by
Lemma~\ref{lem:blockCut} and by lifting a witnessing bisection to
whole fibers. The uniform matrix on the product is $J\otimes J_Y$.
Apply Theorem~\ref{thm:transfer} and Lemma~\ref{lem:attainment},
then use Lemma~\ref{lem:robust} for the error. On the orthogonal
complement of the constants the uniform term vanishes, while both
remaining stochastic matrices are contractions.
\end{proof}

\begin{theorem}\label{thm:graphGap}
Use the dart data of Theorem~\ref{thm:dartProfile}. Let $A,E$ be
stochastic on $V$, with $A_{ij}=0$ if $i,j$ project to distinct
vertices of $F$, and $E_{ii}=0$. Suppose
$\|A-P\|,\|E-J\|\le\delta$. For nonnegative integers $h,b$ assume
$hA,h^2 E$ have integral entries, $b=h^2\mu$, $\mu\ge\msc$ and
$D=2h^2+b\le q$. Then there exists a simple symmetric $Dq$-regular
graph on $V\times Y$ with the score and spectral bounds of
Theorem~\ref{thm:transferGap} for $d=h^2$ and $\gamma=\mc(F)$.
\end{theorem}
\begin{proof}
Use the matrices $P,B,R$ in Theorem~\ref{thm:dartProfile} and
$\mu\in\mathcal M$ by Lemma~\ref{lem:coefficient}. The matrix
\[
 M=(hA)B(hA)+h^2E+bR
\]
is symmetric, integral, nonnegative and of row sum $D$.
It has zero diagonal. Indeed $B$ changes the vertex of $F$, and
neither adjacent step changes it. Choose $M_{ij}$ distinct labels
for each unordered pair, possible since $q\ge D$.
Apply Theorem~\ref{thm:transferGap}.
\end{proof}

\subsubsection{Choice of parameters and construction time}

Fix $\eta>0$. Choose rational $\mu\ge\msc$ close enough to $\msc$
and $\delta>0$ small. Choose a sufficiently large even $h$ divisible
by the denominator of $\mu$. For fixed degree $r$ and all sufficiently
large admissible orders, Alon~\cite[Theorem~1.3]{Alon} constructs
a simple $r$-regular graph deterministically in polynomial time
with nontrivial adjacency eigenvalues of magnitude at most
$2\sqrt{r-1}+1$. Use $r=h$ locally and $r=h^2$ globally. In both
cases the bound divided by $r$ can be made at most $\delta$.
Repeating each edge a sufficiently large constant number of times
ensures that every nonempty cloud and $V$ exceed the corresponding
order cutoffs. The disjoint union of the local normalized walks,
separate on each sheet, gives $A$, and the global normalized walk
gives $E$. On each cloud the constant vector is fixed and the operator norm on its orthogonal complement is at most $\delta$.

Choose a sufficiently large prime $q\ge D$ and apply
Theorem~\ref{thm:graphGap}. With $D_0=Dq$ and $w=h^2q$,
\[
 \frac{D_0}{w}=2+\mu,\qquad
 \frac{\epsilon}{w}=3\delta+\frac{2+\mu}{\sqrt q}.
\]
In particular, we can arrange that
\begin{equation}\label{eq:normalized}
 \left|\frac{\opt(G)}{w}-(\gamma+\off)\right|\le\eta,\qquad
 \frac{\Lambda(G)}{D_0}\le0.51 .
\end{equation}
The lower bound is witnessed by a bisection. The spectral assertion
uses $(1+\msc)/(2+\msc)<0.51$ with strict slack. The choices are
constants for fixed $\eta$, independent of the input graph. The
output order is linear in the number of input edge occurrences,
and its construction takes polynomial time.

\subsection{Hardness factors}\label{sec:hardness}

Suppose it is NP-hard to distinguish $\gamma\ge Y-\xi$ from
$\gamma\le Z+\xi$ for every sufficiently small constant $\xi>0$,
where $\gamma=\mc(F)$ and $Y>Z$. By \eqref{eq:normalized}, every
ratio
\begin{equation}\label{eq:gap}
 \alpha>\frac{Z+\off}{Y+\off}
\end{equation}
is NP-hard for disjoint density on the graphs of Theorem~\ref{ext:gap}. Indeed, choose $\xi,\eta$ so that
$\alpha(Y-\xi+\off-\eta)>Z+\xi+\off+\eta$. A rational threshold
times $w$ strictly between the two bounds separates the instances.
For a randomized algorithm returning feasible pairs with constant
success probability, verification would give a one-sided randomized
decision algorithm and hence $\mathrm{NP}=\mathrm{RP}$.
The transformation starts with arbitrary loopless multigraphs.
For general comparisons of regular and unrestricted constraint
satisfaction problems see Stankovi\'c~\cite{St}. Here the construction
also controls arbitrary partial cuts and the nontrivial spectrum.

\subsubsection{A gap from published results}

The absolute cut fractions matter because of the additive offset.
We give the calculation using the parity gadgets of Trevisan, Sorkin,
Sudan and Williamson~\cite[Lemmas~4.2 and 4.3]{TSSW}. By the proof
of H{\aa}stad's Theorem~5.4~\cite{H}, it is NP-hard to distinguish
systems of three-variable parity equations whose maximum satisfied
fraction is at least $1-\xi$ from those with fraction at most
$(1+\xi)/2$. One can use unweighted lists with repetitions. Start
with smaller slack, round the normalized weights of $m$ equations
to multiples of $1/L$ for $L=O(m/\xi)$, and distribute leftover
units to make the sum one. The total absolute change is at most
$2m/L$. The constants can be chosen to absorb this change.

Take a copy on fresh variables with every right side complemented.
Flipping all bits identifies the optima of the two systems. Their
disjoint union has the same optimum fraction and equally many
right sides of each parity. Use a common anchor vertex. A variable
has value one if its vertex is opposite the anchor.

For even parity take the three variable terminals and the anchor.
For each terminal introduce a fresh center joined to each other
terminal by a single edge and to its own terminal by a path of
length two through a fresh vertex. For odd parity substitute a
fresh terminal for the anchor in this construction and connect it
to the anchor by two edges. The gadgets have 20 and 22 edges,
respectively. Multiplicities are counted, even if terminal variables
coincide.

\begin{lemma}\label{lem:parity}
For fixed variable bits and required parity $r\in\{0,1\}$, the
maximum local cut size is $14+2r+2\ind_{\{\text{equation satisfied}\}}$.
\end{lemma}
\begin{proof}
If $j$ of the other terminal positions differ from a given one, the
best contribution of its center and path is $\max(2+j,4-j)$.
Summing gives 16 for even parity of the four positions and 14 for
odd parity. For the odd gadget optimize the fresh terminal bit,
adding two if it differs from the anchor.
\end{proof}

All auxiliary choices are local. If $s$ is the maximum satisfied
fraction, Lemma~\ref{lem:parity} gives
$\gamma=(15+2s)/21$. Thus we may take $Y=17/21$, $Z=16/21$ in
\eqref{eq:gap}, giving $\alpha_*$. This proves Theorem~\ref{ext:gap}
from published hardness results.

\subsubsection{A sharper gap from optimal Max Cut hardness}

The direct proof of optimal Max Cut hardness~\cite{Direct}
and its exposition by Hadfield~\cite[Theorem~9.1 and Corollary~9.2]{Had}
give a stronger input. We state the implication separately since
this input is a preprint. For rational $0<t<1$ the gap in that
corollary has
\[
 Y=\frac{1+t}{2},\qquad Z=\frac12+\frac{\arcsin t}{\pi}.
\]
This is the gap associated with the noise stability bound in the
Unique Games approach of Khot, Kindler, Mossel and O'Donnell~\cite{KKMO}.
Consequently the direct hardness result implies hardness above
\begin{equation}\label{eq:optimalinput}
 \inf_{0<t<1}
 \frac{1/2+\arcsin(t)/\pi+\off}{(1+t)/2+\off}.
\end{equation}
Continuity allows rational $t$ arbitrarily close to $1/\sqrt2$.
This choice gives a bound below $0.926$.

\begin{lemma}\label{lem:ratios}
With $\off=1/2+\msc$ one has
\[
\begin{gathered}
 \frac{16/21+\off}{17/21+\off}
 =\frac{43+21\sqrt{10}}{47+21\sqrt{10}}<\frac{219}{227},\\
 \frac{3/4+\off}{(1+1/\sqrt2)/2+\off}<\frac{463}{500},
 \qquad \frac{1+\msc}{2+\msc}<\frac{51}{100}.
\end{gathered}
\]
\end{lemma}
\begin{proof}
Clear the positive denominators. The bounds
$3.162<\sqrt{10}<3.1623$ and $1/\sqrt2>0.707$ suffice by substitution.
\end{proof}

\subsubsection{Other normalizations and stronger expansion}

The same gap holds if $\sqrt{st}$ is replaced by any denominator
$g(s,t)\ge\sqrt{st}$ with $g(s,s)=s$, for example $(s+t)/2$
or $\max(s,t)$. The upper bound can only decrease, and the
lower bound uses a bisection. For the arithmetic mean there is a
connection to Wang's matching constraints~\cite{Wang}. Take a
bipartite graph on the two role copies with one edge per arc, and
forbid simultaneous selection of the two copies of each vertex.
The induced average degree is $2e_G(S,T)/(s+t)$. The restriction
of this problem to these graphs is therefore hard to approximate.
Wang studies an induced density with forbidden pairs. An induced
average degree and the geometric score in Charikar's question give
different rewards to unbalanced pairs.

For every fixed $\rho>0$ there is still some constant hardness gap
when $\Lambda(G)/D_0\le\rho$. To see this, add $jJ$ to the ideal
matrix for a fixed nonnegative integer $j$. The disjoint upper
bound increases by at most $j/2$, since $\sqrt{st}\le N/2$.
A bisection gains exactly $j/2$. Add $j$ further copies of the
global expander in the multigraph and take $q$ at least its new
degree $(2+j+\mu)h^2$. The relative error on scale $w$ is at most
\[
 (3+j)\delta+(2+j+\mu)/\sqrt q.
\]
The limiting relative spectral bound is
$(1+\msc)/(2+j+\msc)$, and the bound in \eqref{eq:gap} uses
$\off+j/2$ in place of $\off$. First choose $j$ to get strict
spectral slack and then choose the other parameters.
The limiting hardness threshold remains strictly below one.

\section{How much overlap is allowed?}\label{sec:overlap}

Theorem~\ref{ext:overlap} concerns the same score with
a constraint on how many vertices occupy both roles. We use the
regular graphs above for small overlaps and separate constructions
for a prescribed fraction of the population.

On a $D_0$-regular symmetric graph, taking both sets equal to the
whole vertex set attains $D_0$, an upper bound by the degree
constraint. Thus a minimum overlap presents no difficulty on this
class. A small upper bound or a small prescribed overlap preserves
the hardness gap on the very same graphs.

\subsection{A small upper bound or an exact requirement}

\begin{lemma}\label{lem:mixBound}
Let $G$ be simple symmetric $D_0$-regular of order $N>0$, with
$\Lambda(G)\le\Lambda$ for $\Lambda\ge0$. For any $S,T$, writing
$b=\sqrt{|S||T|}$, one has $e_G(S,T)\le(\Lambda+D_0 b/N)b$.
\end{lemma}
\begin{proof}
Subtract the mean from each indicator. The constant terms give
$D_0b^2/N$. The norms of the two centered indicators are at most
$\sqrt{|S|}$ and $\sqrt{|T|}$. Apply the spectral bound.
\end{proof}

\begin{theorem}\label{thm:overlap}
Under the hypotheses of Lemma~\ref{lem:mixBound}, let $u\ge\opt(G)$.
For $a>0$, $\beta\ge0$, $|S\cap T|\le\beta N$,
\[
 e_G(S,T)\le\max\{\Lambda+D_0a,\ u+D_0\beta/a\}\sqrt{|S||T|}.
\]
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:mixBound} for $b\le aN$. For $b>aN$ delete
$S\cap T$ from $S$. This costs at most $D_0\beta N$ arcs,
and the remaining disjoint pair contributes at most $ub$.
\end{proof}

\begin{lemma}\label{lem:enlarge}
In any graph of even order $N$, let $|S|=N/2$ and $0\le k\le N/2$.
There is a set $T$ with $|S\cap T|=k$,
$e_G(S,T)\ge e_G(S,\comp S)$ and $2\sqrt{|S||T|}\le N+k$.
\end{lemma}
\begin{proof}
Adjoin $k$ vertices of $S$ to $\comp S$ and use the arithmetic
and geometric mean inequality.
\end{proof}

For the gap in Section~\ref{sec:hardness} take $a=1/20$.
The first term in Theorem~\ref{thm:overlap} is at most $0.56D_0$,
strictly below $w(16/21+\off)$ when $\mu$ is sufficiently close
to $\msc$. The second term costs at most $20D_0\beta$ above
the disjoint upper bound. By Lemma~\ref{lem:enlarge} the yes
witness retains at least a fraction $1/(1+\beta)$ of its value.
For any $\alpha>\alpha_*$ choose the errors in \eqref{eq:normalized}
and then $\beta>0$ sufficiently small to preserve strict separation.
This proves the asserted hardness for a small prescribed or maximum
overlap.

\subsection{A minimum overlap}

For an undirected lower bound on the \emph{size} of an induced
subgraph, Khuller and Saha~\cite[Theorem~3.1 in the extended
version]{KS} use a large disjoint clique. A clique of linear order
suffices for a lower bound on the \emph{intersection} of directed
sets, even with arbitrarily many isolated vertices.

Let $F$ be a directed graph on a finite set $V$. Choose $W\subseteq V$
of size $n$ containing every endpoint of every arc of $F$, and
$C\subseteq V$ of size $m$. Let $G$ consist of the complete loopless
symmetric graph on $C$ and $F$ restricted to $V\setminus C$, with
no arcs between them.

\begin{lemma}\label{lem:coreLift}
If $X\subseteq V\setminus C$, then $|C\cup X|=m+|X|$ and
$e_G(C\cup X,C\cup X)=m(m-1)+e_F(X,X)$.
\end{lemma}
\begin{proof}
The components contribute separately.
\end{proof}

\begin{theorem}\label{thm:coreBound}
Suppose $m\ge6n+1$ and $0\le k\le m$. Write $K=m+k$.
For $|S\cap T|\ge K$ there is an $X\subseteq V\setminus C$,
$|X|=k$, satisfying
\[
 K e_G(S,T)\le (m(m-1)+e_F(X,X))\sqrt{|S||T|}.
\]
\end{theorem}
\begin{proof}
Choose any $k$ vertices of $(S\cap T)\setminus C$ as $X$.
Put $u=|S|-K$, $v=|T|-K$, $p=m-|S\cap C|$ and $q=m-|T\cap C|$.
The clique contributes at most $(m-(p+q)/2)(m-1)$ arcs, by
averaging the bounds from each side. Outside the clique, arcs
other than those in $X$ contribute at most $n(u+v+p+q)$, since
each additional vertex in either role contributes at most $n$.
The whole outside contribution is at most $n^2$. Hence with
$B=m(m-1)+e_F(X,X)$, $r=\min(n,u+v)$,
\[
 e_G(S,T)\le B+nr .
\]
Indeed the losses in the clique absorb $n(p+q)$. Also
$\sqrt{|S||T|}\ge\sqrt{K^2+Kr}\ge K+r/3$ since $r\le K$,
and $B\ge3nK$ since $K\le2m$. This proves the claim.
\end{proof}

Apply Lemma~\ref{lem:coreLift} and Theorem~\ref{thm:coreBound}
with disjoint $C,W$ and $k\le n$. The optimum under either
$|S\cap T|\ge K$ or $|S\cap T|=K$ equals
\begin{equation}\label{eq:induced}
 \frac{m(m-1)+\max_{X\subseteq W,\ |X|=k}e_F(X,X)}{m+k}.
\end{equation}
Any isolated vertices in a witness outside $W$ may be replaced by
unused vertices of $W$. For simple symmetric $F$ the inner maximum
is $k(k-1)$ exactly when $F$ has a $k$-clique~\cite{Karp}.

Fix any rational $0<\theta<1$. Choose $m=O_\theta(n)$ so that
$m\ge6n+1$ and $m+k\ge\theta(m+n)$. Add isolates up to
$N=\lceil (m+k)/\theta\rceil$, giving $\lfloor\theta N\rfloor=K$.
Thus these rational threshold problems are NP-complete for every
such fixed fraction, even on symmetric graphs.

This hardness holds for additive error $O(N^{1-\varepsilon})$
for every fixed $\varepsilon>0$. Before applying \eqref{eq:induced},
replace each vertex of the clique instance by a clique of size $r$,
each edge by a complete bipartite graph, and $k$ by $kr$.
For selected proportions $x_i$ of total $k$, the induced arc count
is $r^2 x^{\mathsf T}(I+A_F)x-kr$. This quadratic is convex along
a transfer of mass between two coordinates, since the quadratic
coefficient is $2-2(A_F)_{ij}\ge0$. Starting with two fractional
coordinates, move to an endpoint of the feasible interval without
decreasing the count. Iteration gives integral $x$. Thus the gap
in the count between a clique and the no case is at least $2r^2$.
The gap in \eqref{eq:induced} is $\Omega_\theta(r/n)$ on
$N=\Theta_\theta(nr)$ vertices, where $n$ denotes the original order.
Take $r=n^p$ with $(p+1)\varepsilon>2$.

\subsection{An arbitrary fixed upper fraction}

The preceding clique would be too attractive by itself under a cap
on overlap. Instead use universal vertices. Nearly optimal solutions
will spend nearly the entire overlap allowance there.

\begin{lemma}\label{lem:capDeficit}
Let $P,K,s,t,e,q,\delta,D$ be real with $P\ge4$, $s,t>0$,
$e\le st$, $q,\delta\ge0$, $s+t+\delta=2P$ and
$e+q+K-\delta\le st$. If
\[
 P^2\le K+D+Pe/\sqrt{st},
\]
then $q\le D$, $P\delta\le4D$ and $(P-s)^2,(P-t)^2\le4D$.
\end{lemma}
\begin{proof}
Write $b=\sqrt{st}\le P-\delta/2$. Since $st-e\ge0$,
\[
 P(P-b)+q\le P(P-b)+P(st-e)/b-K+\delta\le D+\delta .
\]
Hence $(P/2-1)\delta+q\le D$, which gives the first bounds.
Also $(P-s)^2=P^2-st-s\delta\le2P(P-b)\le4D$, and similarly for $t$.
\end{proof}

\begin{theorem}\label{thm:portCut}
Let $H$ be a directed graph on $2a$ vertices, $a\ge1$, with
integer $0\le B\le a^2$. Suppose $r\ge1$, $L\ge100a^4r$, $K\ge0$,
$P=aL+K$ and $D=(B+1/2)r^2$. Under the hypotheses of
Lemma~\ref{lem:capDeficit}, suppose there are reals $x_i,y_i\in[0,L]$
on the vertices of $H$ satisfying
\begin{gather*}
 x_i+y_i\ge L-\delta,\qquad s\le K+\sum_i x_i,\qquad t\le K+\sum_i y_i,\\
 \sum_i\min(x_i,y_i)(\max(x_i,y_i)-1)\le q,\qquad
 \sum_{ij\in E(H)}(r+x_i-L)_+(r+y_j-L)_+\le q .
\end{gather*}
Then $H$ has a bisection of cost at most $B$.
\end{theorem}
\begin{proof}
Write $u=\sum_i\min(x_i,y_i)$. The parameter bounds give
$4D<(L/2)^2$ and $64a^2D<rL$. By Lemma~\ref{lem:capDeficit},
$L\delta\le4D$, so $\delta<L/4$.
Each maximum is at least $(L-\delta)/2$, hence at least $1+L/4$.
The first sum bound gives $Lu\le4q\le4D$. Consequently
\[
 w=\delta+u\le8D/L<r/(8a^2),\qquad
 \max(x_i,y_i)\ge L-w.
\]
Take $X=\{i:x_i\ge y_i\}$. Since
$s\le K+|X|L+u$ and $s>P-L/2$, we must have $|X|\ge a$.
Applying the same argument to $t$ and $\comp X$ shows $|X|=a$.
Every arc of this cut contributes at least $(r-w)^2$ to the second
sum. If the cost exceeded $B$ we would have
\[
 q\ge(B+1)(r-w)^2>(B+1/2)r^2,
\]
because $4(B+1)w<r$. This contradicts $q\le D$.
\end{proof}

Use the symmetric bisection instances in Theorem~\ref{thm:maxCut}.
Take integral $r\ge1$, $L=100a^4r$, and $K\ge0$ universal vertices.
Each of the $2a$ base vertices has an independent block of size $L$
with $r$ marked vertices. Start with all arcs between distinct blocks
and all arcs between distinct vertices incident with a universal
vertex. For each arc $ij$ of $H$ delete all arcs from the marked
vertices of block $i$ to those of block $j$. The graph has order
$N=2aL+K$.

A bisection of cost at most $B$ gives a pair $S,T$ containing all
universal vertices on both sides and whole blocks on their assigned
sides. It has overlap $K$ and score at least
$P-(K+Br^2)/P$. Conversely suppose the overlap is at most $K$ and
the score is at least $P-(K+(B+1/2)r^2)/P$.
Write $s=|S|$, $t=|T|$, $e=e_G(S,T)$, and let $q$ count missing
ordered pairs of \emph{distinct} vertices. Then
\[
 \delta=2P-s-t=(N-|S\cup T|)+(K-|S\cap T|)\ge0 .
\]
The missing loops give $e+q+K-\delta\le st$. Let $x_i,y_i$ be the
two side counts in block $i$. At most $\delta$ vertices are omitted
in total. Each block lacks at least $x_i y_i-\min(x_i,y_i)$
nonloop pairs. Each deleted marked rectangle lacks at least the
product of the positive parts in Theorem~\ref{thm:portCut}, and
different arcs give disjoint rectangles. Thus that theorem recovers
a bisection of cost at most $B$.

For fixed rational $0<\theta<1$ take
$K=\lfloor 2aL\theta/(1-\theta)\rfloor$, so
$K=\lfloor\theta N\rfloor$. The separation $r^2/(2P)$ applies to
both $|S\cap T|\le K$ and $|S\cap T|=K$. With $r=a^p$ it is
$\Theta_\theta(a^{p-5})$ on $N=\Theta_\theta(a^{p+5})$ vertices.
Choose $(p+5)\varepsilon>10$. Together with \eqref{eq:induced},
this proves NP-completeness of the rational threshold test and
NP-hardness of additive error $O(N^{1-\varepsilon})$ at every such
fixed fraction for \emph{each} of the relations $\le$, $=$ and
$\ge$. In the additive claims the separation eventually exceeds
twice any specified error bound. Bounded exceptional instances can
be solved by exhaustive search.

These reductions prove Theorem~\ref{ext:overlap}.

\section{Rounding beyond one half}\label{sec:sdp}

We first derive a guarantee of $1/2$ and identify its limitation.
We then prove Theorem~\ref{ext:round} by optimizing over vectors
that represent the two roles of each vertex.

Charikar~\cite{C} observes that an approximation for the unrestricted problem
transfers within a constant factor. Here the loss can be taken to be
two on loopless graphs. Indeed, given $S,T$ with $e=e_G(S,T)>0$,
$s=\abs S$, $t=\abs T$, color each vertex independently red or blue
with equal probabilities. Retain the red vertices of $S$ in $X$
and the blue vertices of $T$ in $Y$. The expectation of
\[
 U=e_G(X,Y)-\frac e4\left(\frac{\abs X}{s}+
                                      \frac{\abs Y}{t}\right)
\]
is zero. At each step choose a color maximizing the conditional
expectation of $U$, breaking ties by maximizing that of
$\abs X+\abs Y$. These quantities can be computed by summing over
arcs and vertices in polynomial time. The pair of expectations
never decreases lexicographically. At the end $U\ge0$ and if $U=0$
then $\abs X+\abs Y\ge(s+t)/2$. Either way both sides are nonempty.
By the arithmetic and geometric mean inequality the score is at
least $d_G(S,T)/2$. Combining this with an unrestricted exact
algorithm gives a deterministic factor two approximation.

The comparison $\opt(G)\ge d(G)/2$ is asymptotically tight. In a
complete symmetric loopless graph of even order $N$, using the whole
vertex set twice gives $d(G)\ge N-1$, and $\opt(G)=N/2$. The next argument competes directly with $\opt(G)$.

\subsection{A semidefinite relaxation}

The algorithm applies to any directed graph. Remove loops and isolated vertices, which cannot increase a positive score. Write $n$ for the remaining order. For each
guess $s,t\ge1$, $s+t\le n$, of the optimal side sizes create a left
and a right role for each vertex. Denote a role by $i$ and the other
role of the same vertex by $\bar i$. Write $i\to j$ for a left and a
right role whose vertices support the corresponding arc.

Maximize $W=\sum_{i\to j}X_{ij}$ over a real positive semidefinite
matrix $X$. With $x_i=X_{ii}$ impose
\begin{align*}
 &0\le x_i\le1,\qquad X_{i\bar i}=0,\qquad
 \sum_{i\ \mathrm{left}}x_i=s,\qquad \sum_{i\ \mathrm{right}}x_i=t,\\
 &X_{ij}\ge0,\qquad X_{ij}+X_{i\bar j}\le x_i
                   \quad\text{for roles of distinct vertices}.
\end{align*}
For a feasible disjoint pair of these sizes the outer product of its
role indicators is feasible and has objective its arc count. Write
$X_{ij}=\langle v_i,v_j\rangle$.

\subsection{The rounding rule}

Fix $1/2\le c\le2$. At level $h\in(0,2]$ make a left role eligible
if $x_i\ge ch$ and a right role eligible if $x_i\ge h/c$.
Put $\kappa=c+c^{-1}$. For each eligible role form
\[
 d_i=\sqrt{\frac{h}{\kappa}}\left(\frac{v_i}{x_i}
             -\ind_{\bar i\ \mathrm{eligible}}\frac{v_{\bar i}}{x_{\bar i}}\right),
\]
omitting the second term when ineligible. By orthogonality, the squared norm is $h/\kappa$
times the sum of the reciprocals of the eligible diagonals at that
vertex. Eligibility bounds this sum by $(1/c+c)/h$, so $\|d_i\|\le1$. Complete $d_i$ to a unit vector $u_i$ with one private
coordinate per vertex, taking opposite signs for its two roles.
Whenever both roles are eligible their unit vectors are antipodal.

Choose an isotropic standard Gaussian vector $g$, retaining an
eligible role if $\langle g,u_i\rangle>0$. The retained roles define
disjoint sets $S,T$. Each eligible role survives with probability
$1/2$. The random hyperplane identity of Goemans and Williamson
\cite{GW} gives, for distinct vertices with eligible roles $i,j$,
\begin{equation}\label{eq:hyper}
 2\Pr(i,j\text{ retained})=L(\rho):=\frac12+\frac{\arcsin\rho}{\pi},
 \qquad \rho=\langle u_i,u_j\rangle=\langle d_i,d_j\rangle .
\end{equation}
Indeed the Gaussian projection onto the span has uniform angle
in the nondegenerate case. Parallel and antipodal vectors give the
endpoint values directly.

\subsection{An arc estimate}

\begin{lemma}\label{lem:angle}
Suppose $0\le z\le1$, $0\le b\le1/2$, $\rho\le1$ and
\[
 \rho\ge -(1-z),\qquad \rho\ge b-\tfrac32(1-z).
\]
Then $L(\rho)\ge z(1/2+b/\pi)$.
\end{lemma}
\begin{proof}
For $\rho\ge0$ use $\arcsin\rho\ge\rho$ and $\pi\ge3$.
For $-1/2\le\rho\le0$ concavity gives $\arcsin\rho/\pi\ge\rho/3$,
so $L(\rho)\ge z/2+b/3$. In the remaining case $z<1/2$ and
\[
 L(\rho)\ge\arccos(1-z)/\pi\ge 2z/3
\]
by concavity in $z$ on $[0,1/2]$. Since $1/2+b/\pi\le2/3$,
this suffices.
\end{proof}

For an arc of positive weight $w=X_{ij}$ name the roles so that
$x=x_i\ge y=x_j$. In this calculation $c$ is the multiplier in
the eligibility threshold for $i$ and $1/c$ that for $j$.
Thus $c$ is inverted if $i$ is the right role.
Write $R=x/y$, $z=w/y$, $p=x_{\bar i}$, $q=x_{\bar j}$ and
$m=\min(R/c,c)$. Both roles are eligible exactly up to level $my$.
Let $P,Q$ indicate eligibility of $\bar i,\bar j$.
Terms with zero indicator are omitted. Expanding
$\langle d_i,d_j\rangle$ and dropping a nonnegative term gives
\[
 \kappa\rho\ge h\left(\frac z x-
    Q\frac{\min(q,x-w)}{xq}-P\frac{y-w}{py}\right).
\]
Indeed $X_{i\bar j}\le\min(q,x-w)$ and $X_{\bar i j}\le y-w$
by the matrix constraints. Put $r=h/y$ and $\sigma=Qh/q$ with the same
zero convention. Since $Ph/p\le c$, this implies
\begin{equation}\label{eq:correlation}
 zr/R-\min(r/R,\sigma(1-z/R))-c(1-z)\le\kappa\rho .
\end{equation}

\begin{lemma}\label{lem:oneLevel}
Suppose $c>0$, $R\ge1$, $0\le z\le1$, $0\le r\le m$,
$0\le \sigma\le1/c$, $\rho\le1$ and \eqref{eq:correlation} holds. Then
\[
 L(\rho)\ge z(1/2+b/\pi),\qquad
 b=\frac{r/R-\min(r/R,\sigma(1-1/R))}{\kappa}.
\]
\end{lemma}
\begin{proof}
Since $r/R\le\min(c,1/c)$ we have $0\le b\le1/2$.
In \eqref{eq:correlation} bounding the minimum by $r/R$ gives
$\rho\ge-(1-z)$. Replacing $z$ by one in the left side increases
it by at most
$(1-z)(r/R+\sigma/R+c)\le3\kappa(1-z)/2$. Thus
$\rho\ge b-3(1-z)/2$. Apply Lemma~\ref{lem:angle}.
\end{proof}

\subsection{Integrating the arc bound by midpoints}

For $c>0$, $R\ge1$, put $k_c=7/(44\kappa)$ and define
\[
 F_c(R)=
 \begin{cases}
   R/(2c)+k_c/c^2,& R\le c^2,\\
   c/2-k_c+k_c(1+c^2)/R,& c^2\le R\le c^2+1,\\
   c/2,& R\ge c^2+1.
 \end{cases}
\]
The values agree at ties.
\begin{lemma}\label{lem:curve}
With $m=\min(R/c,c)$ as above,
\begin{equation}\label{eq:profile}
 F_c(R)=\frac m2+\frac{7m}{44\kappa R}
                   \left(m-\frac{R-1}c\right)_+ .
\end{equation}
\end{lemma}
\begin{proof}
For $R\le c^2$ the positive part is $1/c$. Otherwise $m=c$,
and the positive part vanishes exactly when $R\ge c^2+1$.
\end{proof}

\begin{theorem}\label{thm:arcScore}
Let $c>0$, $R\ge1$, $0\le z\le1$, $\nu\ge0$, $0\le l\le m$,
$c\nu l\le1$. Consider finitely many $r_i\in[0,m]$ with weights
$w_i\ge0$ such that
\[
 \sum_i w_i=m,\qquad \sum_i w_i r_i=m^2/2,\qquad
 \sum_{i:r_i\le l}w_i r_i=l^2/2.
\]
Suppose $\rho_i\le1$ satisfies \eqref{eq:correlation} at $r_i$ with
$\sigma_i=\nu r_i\ind_{\{r_i\le l\}}$. Then
$\sum_i w_i L(\rho_i)\ge z F_c(R)$.
\end{theorem}
\begin{proof}
The condition $c\sigma_i\le1$ allows Lemma~\ref{lem:oneLevel}.
Writing $b_i$ for its correction, the moment identities give
\[
 \sum_i w_i b_i
 =\frac{m^2-\min(1,\nu(R-1))l^2}{2R\kappa}
 \ge \frac{m}{2R\kappa}\left(m-\frac{R-1}{c}\right)_+.
\]
Indeed $l^2\le m^2$ and $\nu l^2\le m/c$. Sum the level estimates,
use $\pi<22/7$ and apply Lemma~\ref{lem:curve}.
\end{proof}

For each $c$, partition $[0,2]$ at all eligibility thresholds,
including both endpoints in the subdivision. Sample a midpoint with
probability equal to half the length of its interval.
In the analysis of one arc, restrict to $0<h<my$ and divide the
midpoints and lengths by $y$ to obtain $r_i,w_i$. For $q>0$ set
$\nu=y/q$, $l=\min(m,q/(cy))$. For $q=0$ use $\nu=l=0$.
The additional endpoint $l$ in the scaled partition makes the
moment conditions exact by the midpoint formula for affine
functions. Thus the \emph{lower bound} for the hyperplane
probability integrates exactly. Theorem~\ref{thm:arcScore}
and \eqref{eq:hyper} give a retention probability of at least
$yz F_c(R)/4=w F_c(R)/4$.

\subsection{Mixing the thresholds}

The baseline $m/2$ at $c=1$ gives one half for every arc.
Hyperplane rounding gives extra weight when $R$ is small.
When $R$ is large, averaging the baselines at $c$ and $1/c$
already gives $(c+c^{-1})/4$.

For $j=0,\ldots,10$ take $a_j=1+j/10$. Choose $j$ with probability
$\omega_j/10^6$, with the weights in increasing order of $j$ given by
\begin{equation}\label{eq:list}
 \begin{gathered}
 531121,\quad90833,\quad102740,\quad69634,\quad142785,\quad27540,\\
 12616,\quad16867,\quad3113,\quad1114,\quad1637 .
 \end{gathered}
\end{equation}
Give $a_j$ and $1/a_j$ equal probability conditional on $j$.

\begin{lemma}\label{lem:certificate}
For $R\ge1$ this distribution satisfies
$\E_c F_c(R)\ge51001/100000$.
\end{lemma}
\begin{proof}
Since $c\le2$, the last branch of $F_c$ applies for $R\ge5$.
Let $\mathcal C$ be the support of the mixture. Sort the distinct
numbers in $\{1,5\}\cup\{c^2,c^2+1\colon c\in\mathcal C\}$
lying in $[1,5]$. For each consecutive pair $\ell,r$, choose the
branch for each $c$ at $(\ell+r)/2$ and sum the weighted coefficients
to write the average minus $51001/100000$ as $AR+B+C/R$. The
following tests hold for these rational coefficients from \eqref{eq:list}.
\[
 \begin{gathered}
 A\ell^2+B\ell+C\ge0,\qquad Ar^2+Br+C\ge0,\\
 A\ell^2<C<Ar^2,\quad B<0\quad\Longrightarrow\quad B^2\le4AC .
 \end{gathered}
\]
They suffice because $A,C\ge0$ and an interior strict minimum
can only occur at $\sqrt{C/A}$. The accompanying
\texttt{rounding.py} implements these tests with fractions.
\end{proof}

\subsection{Selecting the sets deterministically}

For the correct guess of $s,t$, let $e_*\ge1$ be the arc count
of an optimal disjoint pair, so $\opt=e_*/\sqrt{st}$.
A graph without a nonloop arc is trivial. Make the additional guess
$e_*\in\{1,\ldots,st\}$. Use the potential
\begin{equation}\label{eq:potential}
 U_c(S,T)=e_G(S,T)-
 \frac{0.51e_*}{2}\left(\frac{c|S|}{s}+\frac{|T|}{ct}\right).
\end{equation}

\begin{lemma}\label{lem:penalty}
For $s,t,c>0$, $e,x,y\ge0$ and real $f$,
\[
 f-\tfrac{51e}{200}(cx/s+y/(ct))>0
 \quad\Longrightarrow\quad
 f>\tfrac{51}{100}(e/\sqrt{st})\sqrt{xy}.
\]
\end{lemma}
\begin{proof}
Apply the arithmetic and geometric mean inequality to the two costs.
\end{proof}

\begin{lemma}\label{lem:trial}
Let a finite distribution on trials $i$ have nonnegative weights
summing to one. Let $e\ge1$ and suppose gains $g_i$, costs $b_i$
and realized values $v_i$ satisfy
\[
 \E g_i\ge0.51001(e-10^{-6})/4,\qquad \E b_i\le1/2,\qquad
 v_i\ge g_i-51e b_i/200-10^{-6}.
\]
Some realized value is positive.
\end{lemma}
\begin{proof}
The mean of $g_i-51e b_i/200$ is at least
$(0.51001(e-10^{-6})-0.51e)/4>2\cdot10^{-6}$.
\end{proof}

At fixed $c$, with levels weighted by interval lengths divided by two,
the expected side sizes are $s/(4c)$ and $ct/4$. This follows by
summing the eligibility lengths times $1/4$, since each eligible
role survives with probability $1/2$. Thus the expected expression
in parentheses in \eqref{eq:potential} is $1/2$.

Solve the relaxation to additive precision $10^{-6}$ in the objective.
By Theorem~\ref{thm:arcScore} and Lemma~\ref{lem:certificate}, the
expected arc count, averaging also over the reciprocal mixture, is at
least $0.51001(e_*-10^{-6})/4$. Interchanging the names of the
endpoints in the analysis inverts $c$ and preserves its distribution.
Try every $c$ and midpoint. For each such trial obtain a disjoint
pair whose potential is within $10^{-6}$ from below of its Gaussian
expectation, as detailed below. By Lemma~\ref{lem:trial} applied to
the conditional expected arc counts and costs, some trial has
strictly positive realized potential. Both sides must then be
nonempty. Lemma~\ref{lem:penalty} gives the required ratio for the
correct guesses. Return the highest scoring nonempty pair over all
trials, comparing squared scores.

\subsection{Bit complexity}

The relaxation has a rational feasible point $X_0$ with a ball
of Frobenius radius $r_0=1/(64n^2)$ in its affine space of
equalities. Use diagonals $s/n,t/n$ on the respective roles and
off-diagonal entries $1/(8n^2)$ between distinct vertices.
Strict diagonal dominance gives least eigenvalue above $1/(2n)$,
and the linear inequalities have slack at least $1/(8n^2)$.
The body has outer radius at most $2n$ about zero.
The equalities can be eliminated by solving for one diagonal of
each type and setting the fixed zeros, distorting distances by
at most a polynomial factor. Rational symmetric elimination gives
a separation oracle for the semidefinite constraint. A negative
pivot supplies a negative direction. At a zero pivot one can delete
a zero row and column, or find a negative direction in an indefinite
principal submatrix of order two. Lift the direction through the
positive pivots. Schur complements have polynomial bit length by
the determinant formula.

Set $\tau=10^{-8}/n^2$. Rational weak optimization by the ellipsoid
method~\cite{GLS} gives a point $Y$ in the affine space within
$\tau r_0/2$ of the body and with objective at least the optimum
minus $10^{-7}$. Indeed the objective has norm at most $n$, so an
inverse polynomial inward tolerance also suffices by contraction
towards $X_0$. Use $(1-\tau)Y+\tau X_0$. Writing $Y=X+E$ for a
feasible $X$ and $\|E\|_{\mathrm F}\le\tau r_0/2$, this is a convex
combination of $X$ and $X_0+(1-\tau)E/\tau$, both feasible. Since
the optimum is at most $n^2$ the objective loss is below $10^{-6}$.

\subsection{Fixing a hyperplane}

The method of conditional expectations for semidefinite rounding
goes back to Mahajan and Ramesh~\cite{MR}. We include details for
the potential \eqref{eq:potential}, whose dependence on the
hyperplane is especially simple. Use guesses $e_*\le st$.
The potential is a rational linear combination of indicators of
one or two strict linear inequalities, with sum of absolute
coefficients at most $3n^2$.

For each midpoint trial, the Gram matrix of the eligible unit
vectors is rational of polynomial bit length. Between distinct
vertices expand $\langle d_i,d_j\rangle$. Opposite eligible roles
have inner product $-1$. There is an exact rational factorization
of polynomial size. Perform rational $LDL^{\mathsf T}$ elimination
omitting zero pivots with zero row. For each positive pivot $a/b$,
write $ab$ as a sum of squares using its binary expansion.
A power of two with odd exponent is twice the preceding square. Divide the
square roots of the resulting square terms by $b$ to express
$a/b$ as a sum of rational squares. Splitting columns accordingly
gives rational vectors in some polynomial dimension $m$. Opposite
roles remain antipodal.

Fix the coordinates of a standard Gaussian in this dimension one
at a time. Let $M=10^9(m+1)n^2$ and $\eta=1/M$. Use a rational
grid law on $[-M,M]$ obtained by rounding to midpoints of intervals
of length $\eta$, assigning the tail mass to an endpoint interval,
and approximating these weights with total absolute error at most
$\eta$. On any interval, including any convention at its endpoints,
the grid probability differs from the Gaussian one by at most
$4\eta$. Indeed at most two mesh intervals meet a boundary, the
normal density is below one and the tail mass is at most $M^{-2}$.
The weights can be computed in polynomial time. For example integrate
the even-order Taylor polynomial of $\exp(-u)$ at zero with
$u=x^2/2$, through an even degree $O(M^2+\log M)$ with sufficiently
large constant. The factorial remainder gives uniform error below
$M^{-6}$, and this polynomial is nonnegative on $u\ge0$.
Normalize the resulting rational masses. The tail and integrated
errors are together less than $\eta$ in total absolute error.
All terms have polynomial bit length.

Given the other coordinates, each indicator in \eqref{eq:potential}
restricts the next coordinate to an interval, possibly empty.
Thus averaging its conditional expectation on the grid instead
of under the normal law costs at most $4\eta$. At each candidate
midpoint the remaining conditional probability can be computed to
within $8\eta$. Only the span of at most two remaining normals to
the half-spaces matters. Use rational orthogonalization, dropping
dependent directions, then normalize. By rotational invariance the
coordinates in that span are independent standard normals. Use the
product grid there, replacing one coordinate at a time. Membership
tests at grid points reduce to signs of $a+b\sqrt u+c\sqrt v$ for
rational parameters with $u,v\ge0$, decidable by sign checks and
squaring. This procedure also handles constant inequalities and
zero-dimensional spans.

\begin{lemma}\label{lem:conditional}
Suppose the mean of candidate values $f_i$ under a finite probability
law is at least $v-\epsilon$, and approximations $\tilde f_i$ have
$|f_i-\tilde f_i|\le\delta$. Any maximizer $j$ of $\tilde f_i$
satisfies $f_j\ge v-\epsilon-2\delta$.
\end{lemma}
\begin{proof}
Every $f_i$ is at most $\tilde f_j+\delta\le f_j+2\delta$.
\end{proof}

Choose a midpoint maximizing the estimated conditional potential.
By Lemma~\ref{lem:conditional} the loss in expectation per coordinate is at most
$(4+2\cdot8)\eta\cdot3n^2$, since the maximum dominates the grid
average and the probability estimates may err in either direction.
Summing over $m$ coordinates costs less than $10^{-6}$.
The grid and the trials have polynomial size. This proves the
deterministic guarantee.

\subsection{Rational arc weights}

For nonnegative rational weights remove loops and divide all weights
by the largest positive weight, returning score zero if none remains.
Replace arc counts by total weights, including in the linear objective.
The best single arc has score one. Thus for the correct sizes the
optimal arc weight lies in $[1,st]$. Guess its upper rounding to
multiples of $1/(2\cdot10^6)$ in that interval, and use this guess
in the penalty. Solve the relaxation to objective error at most
$1/(2\cdot10^6)$, which the contraction estimate above permits.
The objective is at least the guess minus $10^{-6}$. The arc bound
is linear in the arc weights, and the coefficient sum remains at
most $3n^2$. Lemma~\ref{lem:trial} gives a positive potential for
the rounded guess, which is at least the optimal arc weight. The
comparison of final scores and all rational computations require
only polynomial bit length.

This completes the proof of Theorem~\ref{ext:round}.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}

In a symmetric network the arrows themselves require no
choice of direction. The difficulty comes from assigning
roles. With disjoint roles a split of the wrong size loses
score even if every arrow across it is present. The reduction
uses this penalty to enforce balance. Forbidding only a few
of the possible links at each vertex can then encode a cut.

The degree boundary concerns missing links. In the ratio
lower bound the degree of the network itself is fixed once
the requested ratio is chosen. These statements measure
different obstacles. Duplicating vertices can force a large
absolute error without changing any approximation ratio.
Hardness of relative error requires control of the loss
from imbalance and unused vertices on the scale of the
optimum.

\subsection{Open questions and promising directions}

What is the best fraction of $\opt(G)$ that a polynomial-time
algorithm can guarantee? Theorems~\ref{ext:gap} and~\ref{ext:round}
leave a gap between $0.51$ and $\alpha_*$ under
$\mathrm P\ne\mathrm{NP}$. The conditional improvement
\eqref{eq:optimalinput} still leaves room on both sides.
How does the optimal fraction depend on a cap on $|S\cap T|$?
Theorem~\ref{ext:overlap} gives a ratio obstruction for small caps
and an additive obstruction for all fixed fractions.

The rounding estimate in
\eqref{eq:correlation} discards a nonnegative cross term and
bounds one opposing role by its worst permitted value. A joint
bound on both roles could improve the guarantee for arcs whose
diagonal entries are comparable. An example where the relaxation
itself overestimates the optimum by a large factor would put a
limit on this approach.

The triangle example limits how far the matching
weight can be reduced in the present construction. A different
way to control omitted vertices and unequal side sizes might
lower the offset $\off$. Formula~\eqref{eq:gap} shows directly
how much each reduction in that offset would improve the bound.

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) assisted with literature
searches, the reductions, the rounding algorithm, numerical
certificates, writing, Lean proofs and tests. Separate AI
reviews examined the reductions, the approximation analysis
and the correspondence with Lean. No human verification
is claimed.

\subsection{Lean formalization}

The Lean~4 library \texttt{DisjointDensity}~\cite{leanDisjointDensity}
counts ordered arcs on finite vertex types. The declarations
\texttt{squared} and \texttt{fixedDegree} give the integer
certificate and the reduction from Simple Max Cut, including
the connected regular bipartite complement. The identity
\texttt{scaling} gives the exact effect of duplication on
loopless inputs. The theorem \texttt{graphGap} proves the score
and spectral inequalities under incidence and mixing hypotheses.
The overlap proofs include the bounds for a shared core and
for the edges leaving it.

For rounding, Lean starts from~\eqref{eq:correlation} and
finite level sums. It checks the rational certificate for the
threshold mixture and the inequalities used for deterministic
selection. The finite tests enumerate small graphs and check
the mixture with rational arithmetic.

The complexity deductions, the algorithm for paths and cycles,
the hardness and expander inputs, the semidefinite relaxation,
the Gaussian probability formula and the numerical implementation
are arguments in the text. The formalization does not model
computational complexity.


\begin{thebibliography}{99}
\raggedright

\bibitem{Alon}
N. Alon,
\emph{Explicit expanders of every degree and size},
Combinatorica \textbf{41} (2021), 447--463.
\doi{10.1007/s00493-020-4429-x}.

\bibitem{BCLS}
T. N. Bui, S. Chaudhuri, F. T. Leighton and M. Sipser,
\emph{Graph bisection algorithms with good average case behavior},
Combinatorica \textbf{7} (1987), 171--191.
\doi{10.1007/BF02579448}.

\bibitem{C}
M. Charikar,
\emph{Greedy approximation algorithms for finding dense components in a graph},
APPROX 2000, Lecture Notes in Comput. Sci. \textbf{1913}, Springer, 2000, 84--95.
\doi{10.1007/3-540-44436-X_10}.

\bibitem{GJS}
M. R. Garey, D. S. Johnson and L. Stockmeyer,
\emph{Some simplified NP-complete graph problems},
Theoret. Comput. Sci. \textbf{1} (1976), 237--267.
\doi{10.1016/0304-3975(76)90059-1}.

\bibitem{GW}
M. X. Goemans and D. P. Williamson,
\emph{Improved approximation algorithms for maximum cut and satisfiability problems using semidefinite programming},
J. ACM \textbf{42} (1995), 1115--1145.
\doi{10.1145/227683.227684}.

\bibitem{GLS}
M. Gr\"otschel, L. Lov\'asz and A. Schrijver,
\emph{Geometric Algorithms and Combinatorial Optimization},
Algorithms and Combinatorics \textbf{2}, Springer, 1988.
\doi{10.1007/978-3-642-97881-4}.

\bibitem{Had}
S. Hadfield,
\emph{On the proof of optimal hardness of approximation for MaxCut},
preprint (2026). \hexref{2612.03595v1}.

\bibitem{H}
J. H{\aa}stad,
\emph{Some optimal inapproximability results},
J. ACM \textbf{48} (2001), 798--859.
\doi{10.1145/502090.502098}.

\bibitem{JJK}
V. Jel\'inek, E. Jel\'inkov\'a and J. Kratochv\'il,
\emph{On the hardness of switching to a small number of edges},
J. Graph Theory \textbf{113} (2026), 237--251.
\doi{10.1002/jgt.70063}.

\bibitem{Karp}
R. M. Karp,
\emph{Reducibility among combinatorial problems},
in \emph{Complexity of Computer Computations}, Plenum, 1972, 85--103.
\doi{10.1007/978-1-4684-2001-2_9}.

\bibitem{KKMO}
S. Khot, G. Kindler, E. Mossel and R. O'Donnell,
\emph{Optimal inapproximability results for MAX-CUT and other 2-variable CSPs?},
SIAM J. Comput. \textbf{37} (2007), 319--357.
\doi{10.1137/S0097539705447372}.

\bibitem{KS}
S. Khuller and B. Saha,
\emph{On finding dense subgraphs},
ICALP 2009, Lecture Notes in Comput. Sci. \textbf{5555}, Springer, 2009, 597--608.
\doi{10.1007/978-3-642-02927-1_50}. \href{https://www.cs.umd.edu/~samir/grant/ICALP09.pdf}{Extended version}.

\bibitem{Ma}
C. Ma, Y. Fang, R. Cheng, L. V. S. Lakshmanan, W. Zhang and X. Lin,
\emph{On directed densest subgraph discovery},
ACM Trans. Database Syst. \textbf{46} (2021), no. 4, article 13, 1--45.
\doi{10.1145/3483940}.

\bibitem{MR}
S. Mahajan and H. Ramesh,
\emph{Derandomizing approximation algorithms based on semidefinite programming},
SIAM J. Comput. \textbf{28} (1999), 1641--1663.
\doi{10.1137/S0097539796309326}.

\bibitem{Direct}
OpenAI,
\emph{A direct proof of optimal Max-Cut hardness},
preprint, 23 September 2026, public release 6 October 2026.
\href{https://github.com/openai/math/tree/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/A-Direct-Proof-of-Optimal-Max-Cut-Hardness-September-23-2026}{Preprint}.

\bibitem{RVW}
O. Reingold, S. Vadhan and A. Wigderson,
\emph{Entropy waves, the zig-zag graph product, and new constant-degree expanders},
Ann. of Math. (2) \textbf{155} (2002), 157--187.
\doi{10.2307/3062153}.

\bibitem{St}
A. Stankovi\'c,
\emph{On regularity of Max-CSPs and Min-CSPs},
Inform. Process. Lett. \textbf{176} (2022), 106244.
\doi{10.1016/j.ipl.2022.106244}.

\bibitem{TSSW}
L. Trevisan, G. B. Sorkin, M. Sudan and D. P. Williamson,
\emph{Gadgets, approximation, and linear programming},
SIAM J. Comput. \textbf{29} (2000), 2074--2097.
\doi{10.1137/S0097539797328847}.

\bibitem{leanDisjointDensity}
\leansource{DisjointDensity}{directed density on disjoint sets}
  {https://github.com/vltanh/network-science-open-questions/tree/165fda8fb2b3d5d420c3cd04bdc25cf7be69ca85/answers/packages/charikar2000.2-hardness/lean}

\bibitem{Wang}
J. Wang,
\emph{Approximation algorithm for extracting densest subgraph over matching-like constraints},
Discrete Appl. Math. \textbf{380} (2026), 511--528.
\doi{10.1016/j.dam.2025.10.060}.

\end{thebibliography}
\end{document}